\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{914422}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Matching after locations are revealed},pdfauthor={Jaden Wong},pdfsubject={Hall deficiency with uncertain positions and a shared outage budget}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Graph algorithms}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Matching after locations\\are revealed\par}
\vspace{.55em}
\noindent{\Large Hall deficiency with uncertain positions and a shared outage budget\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05C70}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
A client accepts a set of sites. Each server can appear anywhere in its own uncertainty set, and up to $k$ servers may be lost. Once the positions and losses are known, an assignment matches as many clients as possible. We express the worst number left unmatched as a maximum over sets of sites, using only two containment counts. When both families are circular arcs, the expression reduces to packing separated intervals. A dynamic program handles all outage budgets up to $k$ with constant work per candidate interval and budget after preprocessing. For unequal costs we compute the minimum budget required to leave at least $d$ clients unmatched, simultaneously for all $d$. With $N$ sites, $n$ clients and $m$ servers the algorithm uses $O(n+m\log(2+m)+N^3(n+1))$ arithmetic operations and comparisons. A required arc has a convex price function even when the optimum over witnesses is nonconvex. We also characterize perfect service by individual arc tests and give a sharp bound on the loss from fixing assignments in advance.
\end{abstract}

\section{Positions before assignments}

A dispatch service has three clients, each willing to travel to any site except one particular site. The three excluded sites are distinct. One server is stationed at a fourth site accepted by everyone. Two other servers can each appear anywhere, even at the same site. The dispatcher sees all locations before making assignments.

Every realization admits a perfect assignment. Each client can use the stationary server. Any two clients between them accept every site, hence have access to all three servers. Hall's condition holds. Yet only one client can be assigned a specific server in advance with certainty of service. Each mobile server may appear at the one site its designated client refuses.

The example uses a circular arrangement of the four sites. Each client's acceptable sites form a circular arc, as does each server's set of possible positions. We first give a formula on general finite site sets. The circle will allow a polynomial algorithm even when a single bad realization can involve several disjoint areas.

\lead{Model and quantifiers}
Let $V$ be a nonempty finite set, and take positive integers $n,m$. Clients $1,\ldots,n$ have nonempty acceptance sets $R_i\subseteq V$. Servers $1,\ldots,m$ have nonempty uncertainty sets $U_j\subseteq V$. Repeated sets are allowed, and individual members are distinguishable. An outcome chooses $x_j\in U_j$ independently in the sense that all joint choices are permitted. It also removes a set $D$ of at most $k$ servers, with $0\le k\le m$. No probability law is assumed. The graph of this outcome has edges
\[
             ij\quad\text{when}\quad j\notin D,\quad x_j\in R_i.
\]
Every server has capacity one, even if several servers occupy the same site. A matching uses each client at most once. Write $\nu(x,D)$ for its maximum size and put
\[
               \Delta_k=\max_{x,D}\bigl(n-\nu(x,D)\bigr).
\]
Thus $n-\Delta_k$ clients can always be served, and a particular outcome prevents any better guarantee.

\lead{Context}
Hall's theorem \cite{hall} provides a certificate for an individual outcome. Robust assignment with vulnerable nodes \cite{robust} considers preparing a graph that retains assignment capacity under failures. Zenklusen \cite{interdict} studies edge and vertex interdiction for weighted matchings in a fixed graph. With singleton uncertainty sets our weighted outage model specializes to deleting vertices on the server side of a fixed bipartite graph with unit edge weights. General regions give the adversary an additional choice of the graph through the positions of the servers. Work on circular convex bipartite graphs \cite{circle} provides algorithms when a fixed circular ordering makes neighborhoods consecutive. Here the order of the realized servers may itself change. We work instead with the common order of the sites and derive an optimization problem over that order.

\section{Eliminating all realizations}

For $A\subseteq V$ define the two containment counts
\[
       a(A)=|\{i:R_i\subseteq A\}|,\qquad
       b(A)=|\{j:U_j\subseteq A\}|.
\]
Clients counted by $a(A)$ cannot go outside $A$. Servers counted by $b(A)$ cannot avoid it. Write $[z]_+=\max(0,z)$.

\begin{thm}[Containment formula]\label{main}
For arbitrary finite site sets,
\begin{equation}\label{objective}
       \Delta_k=\max_{A\subseteq V}
                 \left\{a(A)-[b(A)-k]_+\right\}.
\end{equation}
A maximizing set can be chosen as a union of acceptance sets. From any maximizer one can construct a worst realization by placing every avoidable server outside it and removing up to $k$ forced servers inside.
\end{thm}

\begin{proof}
For a fixed outcome let $N(S)$ be the set of neighbors of a set $S$ of clients. The number of unmatched clients in a maximum matching equals
\[
                    \max_S\{|S|-|N(S)|\}.
\]
Each difference is a lower bound. If their maximum is $d$, add $d$ new servers adjacent to all clients. Every nonempty client set now has at least as many neighbors as members. Hall's theorem gives a matching covering the clients in the enlarged graph. Removing the new servers loses at most $d$ matches.

We can maximize over $S$ and outcomes in either order since both are maxima over a finite product. Fix $S$ and set $A_S=\bigcup_{i\in S}R_i$. Before losses a server contributes to the neighborhood precisely when its realized location belongs to $A_S$. The smallest possible pre-loss count is $b(A_S)$. For every unforced server choose a point of $U_j\setminus A_S$. These choices can be made simultaneously. Removing as many forced servers as the budget permits gives
\begin{equation}\label{hallS}
       \Delta_k=\max_S\{|S|-[b(A_S)-k]_+\}.
\end{equation}
Since $a(A_S)\ge |S|$, this is at most the right side of \eqref{objective}.

In the other direction, take all clients whose acceptance sets lie in a proposed $A$. Their union lies in $A$, which can only decrease the forced count relative to $b(A)$. Equation~\eqref{hallS} gives the reverse inequality. This replacement by a union proves the assertion about maximizers. Finally the proposed placements and removals leave at most $[b(A)-k]_+$ neighbors for those $a(A)$ clients, certifying the worst loss.
\end{proof}

The proof does not interchange a minimum matching guarantee with a choice of a single matching. Hall deficiency expresses an outcome's loss as a maximum, which is why the adversarial operations can be combined.

\subsection{Dependence can change the answer}

Let $V=\{1,2\}$, with one client accepting only each site and two servers each allowed at both sites. Independent placement permits both servers at one site, so $\Delta_0=1$. If they are required to occupy different sites, every realization is perfect. The same marginal uncertainty sets then yield a different answer. In Theorem~\ref{main} the simultaneous avoidance of $A$ is exactly the step that would fail.

\section{The cost of one additional unmatched client}

For a tolerated number $d$ of unmatched clients, define $K_d$ as the smallest budget in $\{0,\ldots,m\}$ with $\Delta_k>d$. Use $+\infty$ when no such budget exists.

\begin{prop}[Failure threshold]\label{threshold}
For $0\le d<n$,
\begin{equation}\label{failure}
        K_d=\min_{A:\ a(A)>d}
               [b(A)-a(A)+d+1]_+ .
\end{equation}
For $d\ge n$ the threshold is infinite. Moreover
\[
                 0\le\Delta_{k+1}-\Delta_k\le1
                 \qquad(0\le k<m).
\]
\end{prop}
\begin{proof}
A set with at most $d$ clients cannot certify a larger loss. For $a(A)>d$, strict failure is equivalent to
$[b(A)-k]_+\le a(A)-d-1$. The right side is nonnegative, so the smallest permitted $k$ is the term in \eqref{failure}. It does not exceed $b(A)$. Take the minimum. The last inequalities follow because every individual term of \eqref{objective} is nondecreasing in $k$ and increases by at most one per step. Maximizing preserves both bounds.
\end{proof}

The successive increments need not decrease. With one client accepting all sites and two servers the losses are $0,0,1$. They need not increase either. One client with a single acceptable site, one server fixed there and one fixed elsewhere gives $0,1,1$. Thus linear interpolation between a few budget values can miss the integer threshold.

\section{Circular arcs}

Now take $V=\mathbb Z/N\mathbb Z$ in the natural cyclic order. An arc is a nonempty set of consecutive sites, possibly the whole circle. Assume all $R_i$ and $U_j$ are arcs. A nonempty proper set $A$ decomposes uniquely into maximal runs $I_1,\ldots,I_r$ of consecutive selected sites, separated by at least one omitted site. For an arc $I$ write $a_I=a(I)$ and $b_I=b(I)$.

\begin{lem}[Components]\label{add}
For any proper $A$,
\[
                 a(A)=\sum_{\ell=1}^r a_{I_\ell},\qquad
                 b(A)=\sum_{\ell=1}^r b_{I_\ell}.
\]
Empty sums are zero.
\end{lem}
\begin{proof}
Every counted arc is connected and nonempty. If it lies in $A$ it lies in exactly one component. Conversely containment in a component implies containment in $A$. This works for both families.
\end{proof}

At budget zero the objective for a proper set is additive, with run weight $a_I-b_I$. For positive budgets there is a shared allowance for removing supply. A useful special case still has a test involving only single arcs.

\begin{thm}[Perfect service]\label{perfect}
Every outcome admits an assignment covering every client if and only if every arc $I$ with $a_I>0$, including the whole circle when applicable, satisfies
\[
                              b_I\ge a_I+k.
\]
\end{thm}
\begin{proof}
Necessity follows on taking $A=I$ in \eqref{objective}. For sufficiency consider a proper set with positive client count. At least one component contains a client. Sum the tests over all components having positive counts. The total server count is at least the total client count plus $k$ for each such component, hence at least $a(A)+k$. Sets with no clients contribute at most zero. The full circle has its own test. The empty set attains zero.
\end{proof}

For $n>0$ the greatest budget preserving perfect service, when service is possible at zero, is therefore $\min_{I:a_I>0}(b_I-a_I)$. The test does not determine the size of a positive deficiency by itself.

\begin{ex}[Two separated shortages]\label{short}
On four consecutive sites $0,1,2,3$ put two clients at each of sites $0$ and $2$ with singleton acceptance sets. Put one fixed server at each of $0,2$ and two at each of $1,3$. At budget zero each singleton client site contributes one unit of deficiency. Any connected arc containing both client sites contains at least one of the two supply sites and therefore has at least four servers. Thus the largest single-arc deficiency is one. The set $\{0,2\}$ certifies two, which is the actual loss. At budget one this set certifies three. Giving each component its own budget one would incorrectly predict four.
\end{ex}

\section{A recurrence without a budget convolution}

Omit a site $v$ and number the remaining sites $1,\ldots,N-1$ clockwise after it. Consider subsets of each prefix. Let $F_j(t)$ be the maximum of
\[
                     a(A)-[b(A)-t]_+
\]
over subsets of the first $j$ sites, where containment is still evaluated on the original circle. Put $F_0(t)=0$. For a candidate last component $I=[i,j]$ set $p=\max(0,i-2)$. The missing site $i-1$, when present, separates $I$ from the earlier components.

\begin{thm}[Prefix recurrence]\label{prefix}
For $1\le j<N$ and $0\le t\le k$,
\begin{align}
  F_j(t)=\max\bigg\{&F_{j-1}(t),\nonumber\\
   &\max_{1\le i\le j}\big\{
       a_I-[b_I-t]_++F_{\max(0,i-2)}([t-b_I]_+)
                      \big\}\bigg\},\quad I=[i,j].\label{dp}
\end{align}
The maximum of $F_{N-1}(k)$ over all choices of omitted site, together with $n-[m-k]_+$ for the full circle, equals $\Delta_k$.
\end{thm}
\begin{proof}
A subset omitting site $j$ gives the first term. Otherwise choose its last component $I$ and let $A'$ denote the earlier part in the prefix of length $p$. Conversely any subset of that prefix combines with $I$ with at least one omitted site between them. The components then have additive counts by Lemma~\ref{add}.

For arbitrary nonnegative counts $u,v$ and budget $t$ one has
\begin{equation}\label{charge}
     [u+v-t]_+=[v-t]_++[u-[t-v]_+]_+ .
\end{equation}
If $t\le v$ the right side is $v-t+u$. If $t>v$ it is $[u-(t-v)]_+$. Apply this identity with $u=b(A')$ and $v=b_I$. For fixed $I$ the earlier optimization uses the single budget $[t-b_I]_+$. Maximizing over the last component proves the recurrence. Every proper set omits a site, and the full set is evaluated separately.
\end{proof}

The identity explains why spending on the final component first works even though the components have different numbers of clients. The expression charges for the total forced supply. A surviving surplus on one component can make that particular witness less effective, in which case another subset can be selected. Allocating a separate shortage score to each component before maximizing would obscure this feature.

\subsection{Tabulating containment counts}

Represent each proper arc by its start $i$ and length $\ell$ in $\{1,\ldots,N-1\}$. This representation is unique because the preceding site is outside the arc. Let $H(i,\ell)$ count input client arcs starting at $i$ of length at most $\ell$. Form these lists by counting exact lengths and taking prefix sums. With $A(i,0)=0$ the containment counts satisfy
\[
            A(i,\ell)=H(i,\ell)+A(i+1,\ell-1),
\]
where $i+1$ is read cyclically. Indeed every contained arc starting at $i$ is counted in the first term. A contained arc with a different start must omit the first site, since it cannot enter that site through its excluded predecessor. It lies wholly in the remaining suffix. The same computation gives the server counts. Full-circle input arcs are kept only for the full-circle test.

\begin{cor}
Given starts and lengths, all $\Delta_t$ for $0\le t\le k$ can be computed in
\[
         O(n+m+N^2+N^3(k+1))
\]
operations and $O(N^2+N(k+1))$ extra space. The perfect-service test alone takes $O(n+m+N^2)$ operations.
\end{cor}
\begin{proof}
The two tables use $O(N^2)$ entries and linear input processing. Each cut requires $O(N^2)$ intervals, with one constant-time transition per budget and interval by \eqref{dp}. Retain a running best value per budget and reuse the table between cuts. The perfect-service test reads only the arc counts. If $N=1$ all proper subsets are empty, and comparison with the full circle suffices.
\end{proof}

For a particular budget store the best cut and recompute its prefix table with maximizing choices. Backtracking yields a witnessing set. Theorem~\ref{main} then provides placements and the list of lost servers. An ordinary maximum matching on this outcome can be used to exhibit an assignment of size $n-\Delta_k$.

\section{How much does waiting buy?}

A fixed assignment here means a matching of particular clients to particular servers chosen before any positions or outages are known. Its score is the number of its pairs still usable in the realized outcome. There is no reassignment. Let $S_k$ be the best worst-case score of such a matching. This convention permits some assigned pairs to fail. Requiring every pair in the initial matching to be invulnerable to every outage would give a different quantity.

Call $ij$ a safe pair if $U_j\subseteq R_i$ and denote by $\sigma$ the maximum matching size in the graph of safe pairs. For any proposed matching, every unsafe pair can be made unusable simultaneously by moving the server outside its assigned client's acceptance set. This uses independence and the fact that no two pairs of the matching use the same server. Deleting up to $k$ of the remaining servers then gives the exact fixed-assignment value
\begin{equation}\label{static}
                           S_k=[\sigma-k]_+ .
\end{equation}

\begin{thm}[Sharp fixed-assignment guarantee]\label{gap}
Suppose $n\ge1$ and adaptive service is perfect, so $\Delta_k=0$. Then
\[
                        S_k\ge [\min(n,k+1)-k]_+ .
\]
For every $n\ge1$ and $k\ge0$ equality is possible on a circle with $m=n+k$ servers. Thus the least possible fixed guarantee is one when $k<n$ and zero otherwise.
\end{thm}
\begin{proof}
Taking $A=R_i$ in Theorem~\ref{main} shows that each client has at least $k+1$ safe neighbors. Process any $\min(n,k+1)$ clients in succession. At each step at most $k$ servers have already been used, so an unused safe neighbor exists. This proves $\sigma\ge\min(n,k+1)$ and the bound follows from \eqref{static}.

For equality take sites $0,1,\ldots,n$ in cyclic order. Client $i$ accepts $V\setminus\{i\}$ for $1\le i\le n$. There are $k+1$ servers fixed at site zero and $n-1$ servers free to move over the whole circle. All sets are arcs. A singleton client has $k+1$ forced servers, so after outages it retains a neighbor. The union of the acceptance sets of any two distinct clients is $V$. Hence any group of at least two clients retains at least $m-k=n$ neighbors. This proves adaptive perfection by Hall's theorem. The safe graph consists precisely of the pairs incident to fixed servers, giving $\sigma=\min(n,k+1)$ as required.
\end{proof}

The proof separates two kinds of independence. Avoiding many different clients simultaneously is possible against a preassigned matching because each mobile server has a single target to avoid. In a Hall witness the server must avoid the \emph{union} of all target sets. In the construction this union becomes the whole circle as soon as the witness contains two clients. This distinction accounts for the gap.

\section{An extension to nonuniform outages}

The containment reduction also handles servers with different costs of failure. Give server $j$ a positive integral cost $w_j$. The adversary can spend up to $B$ in total. For a set $A$ let
\[
  \lambda_A(t)=\max\left\{|D|:D\subseteq\{j:U_j\subseteq A\},
                           \ \sum_{j\in D}w_j\le t\right\}.
\]
It is the number of cheapest forced servers affordable at budget $t$. If there are ties, any tied choices realizing that number work. The exact weighted deficiency is
\begin{equation}\label{weighted}
              \max_A\{a(A)-b(A)+\lambda_A(B)\}.
\end{equation}
Indeed, for a fixed union of acceptance sets the avoidable servers can still be placed outside. An exchange that replaces a lost expensive forced server by a cheaper surviving forced server preserves the lost count and releases budget. This proves the claimed cheapest-first rule. Enlarging the forced set cannot lower the smallest number of survivors, because any deletion pattern on the larger set restricts to a feasible pattern on the smaller one. Thus the passage from client sets to arbitrary site sets in Theorem~\ref{main} still applies.

For a proper circular selection with components $I_\ell$, every forced server belongs to one component. The correct way of combining the savings functions is therefore
\[
  \lambda_A(t)=
    \max_{\substack{t_\ell\ge0\ \mathrm{integral}\\\sum_\ell t_\ell\le t}}
                              \sum_\ell\lambda_{I_\ell}(t_\ell).
\]
To see both inequalities, split a feasible lost set by component, then conversely unite feasible choices made under the displayed allocation. The prefix recurrence now changes its last-component term to
\[
  a_I-b_I+\max_{0\le z\le t}
       \bigl\{\lambda_I(z)+F_{\max(0,i-2)}(t-z)\bigr\},
\]
where $F$ refers to the weighted objective \eqref{weighted}. The same proof by separation of the last run gives correctness. After tabulating the arc functions the recurrence costs $O(N^3(B+1)^2)$ operations for all cuts. For example, to prepare the functions one can sort all servers once in order of increasing cost, filter this list separately for every arc, and scan its resulting prefix costs against the increasing budgets $0,\ldots,B$. The cost of this simple preprocessing is $O(m\log(2m)+N^2(m+B+1))$ with constant-time arc containment tests from the endpoint representation.

The budget split is substantive here. Consider two separated components. The earlier component contains two unit-cost forced servers and the last contains one forced server of cost two. At budget two, exhausting the allowance on the last component loses one server. Spending it on the earlier component loses two. The simplification in \eqref{charge} used identical costs, and it would give a wrong rule if one simply charged the entire cost of the last component first.

\section{Computing every weighted threshold}

The dependence on $B$ can be eliminated. Let $W=\sum_j w_j$ and let $T(d)$ denote the least total outage cost permitting at least $d$ clients to go unmatched in a maximum matching, for $0\le d\le n$. All these prices are finite since losing every server costs $W$. Once $T$ is known, the worst deficiency at budget $B$ is the largest $d$ with $T(d)\le B$. Repeated values of $T$ are allowed. The unit-cost threshold of Proposition~\ref{threshold} is $T(d+1)$ for $d<n$.

\begin{thm}[All weighted thresholds]\label{allcosts}
For arcs on $N$ sites, given by starts and lengths, the full sequence $T(0),\ldots,T(n)$ can be computed using
\[
        O\bigl(n+m\log(2+m)+N^3(n+1)\bigr)
\]
arithmetic operations and comparisons. The number of operations is independent of the magnitudes of the outage costs. The integer operands require $O(\log(2+N+n+m+W))$ bits.
\end{thm}

The distinction between two price functions is important. One is the cost of obtaining a prescribed contribution from an arc that is required to appear. The other allows a choice of witnesses and includes the possibility of omitting the arc. We will use convexity of the first function only.

\subsection{The cost of a required component}

Write $S_I$ for the sum of costs of all servers forced into $I$. Sort those costs as $w_{I,1}\ge\cdots\ge w_{I,b_I}$ and extend the list by zeros. To get a contribution of at least $y$ from component $I$, for $0\le y\le a_I$, the attacker may retain at most $a_I-y$ forced servers. A cheapest plan keeps the most expensive servers up to this limit. Its cost is
\begin{equation}\label{componentcost}
             C_I(y)=S_I-\sum_{\ell=1}^{a_I-y}w_{I,\ell}.
\end{equation}
This applies also to the whole circle. An exchange of a retained server for a more expensive lost one never raises the cost. The plan is feasible since all other servers that can avoid the selected set may be placed outside it.

The first difference $C_I(y+1)-C_I(y)=w_{I,a_I-y}$ is nonnegative and nondecreasing. Thus $C_I$ is discretely convex. An arc with more forced servers than clients may have $C_I(0)>0$. For example, put two clients and four servers at one site, with costs $1,1,4,4$. The prices for requiring the site as a component are
\[
                 (C_I(0),C_I(1),C_I(2))=(2,6,10).
\]
The optimum allowing omission is $(0,6,10)$, since the empty witness costs zero and the only nonempty witness is that site. Its successive increments are six and four. Replacing the first entry of every component price by zero would destroy precisely the convexity needed below.

\subsection{The recurrence in the number of unmatched clients}

Fix a cut as in Theorem~\ref{prefix}. For a prefix of $j$ sites let $r_j$ be the number of client arcs entirely inside it. Put $r_0=0$. Define $P_j(d)$ to be the minimum cost of a witness contained in this prefix contributing at least $d$, for $0\le d\le r_j$. Here a witness consists of a selected set of sites and losses of forced servers. Its contribution is the number of contained client arcs minus its surviving forced supply. The whole prefix can certify $r_j$ by losing all its forced servers. Thus the finite domain has no gaps and $P_j(0)=0$.

For a proposed final component $I=[i,j]$ take $p=\max(0,i-2)$ and define
\begin{equation}\label{combine}
       G_I(d)=\min_{\substack{0\le x\le r_p\\0\le d-x\le a_I}}
                     \{P_p(x)+C_I(d-x)\}.
\end{equation}
Use $+\infty$ for an empty minimum and for missing entries in any table. Start at $P_0(0)=0$. Then
\begin{equation}\label{inverseDP}
       P_j(d)=\min\left(P_{j-1}(d),\
                         \min_{1\le i\le j}G_{[i,j]}(d)\right).
\end{equation}

\begin{proof}[Proof of the recurrence]
Every finite term gives a witness. For a convolution term combine a prefix witness with the chosen last run. The two sets are separated, so no client or server arc contained in the union straddles the two parts. Their contributions and outage costs add. The skip term simply retains the old witness.

For the other direction start with an optimum and discard any component whose contribution is nonpositive. This cannot lower the score or raise the cost, because every forced server and every contained client arc belongs to a single component. The remaining set either omits $j$ or ends with a run $I$. In the latter case let $u,v$ be the nonnegative contributions of the preceding part and the final run. We have $u+v\ge d$. Take $x=\min(u,d)$. Then $0\le d-x\le v$, so the two realized costs bound the corresponding entries of \eqref{combine} from above. This proves \eqref{inverseDP} even for witnesses exceeding the requested score.
\end{proof}

Taking the minimum over the final rows of all cuts and the whole-circle price $C_V(d)$ gives $T(d)$. At $d=0$ the skip terms ensure that the minimum is zero. At $d=n$ all clients can be forced to go unmatched, sometimes without losing all servers. An avoidable server outside the union of every client's acceptance set can never help a client in that realization.

\subsection{Linear work for a fixed last component}

Equation~\eqref{combine} is a minimum-plus convolution of an arbitrary sequence with a convex one. The linear-time method for this case is classical \cite{brand,smawk}. We include the matrix argument because the boundary values and the nonconvex prefix matter for this application.

Extend $C_I$ to all integers by setting
\[
 \widehat C_I(y)=
 \begin{cases}
 C_I(0)-(W+1)y & y<0,\\
 C_I(y) & 0\le y\le a_I,\\
 C_I(a_I)+(W+1)(y-a_I) & y>a_I .
 \end{cases}
\]
The new outer slopes are $-(W+1)$ and $W+1$, so convexity is preserved even if $a_I=0$. Form the implicit matrix
\[
          M(d,x)=P_p(x)+\widehat C_I(d-x)
\]
for $0\le d\le r_p+a_I$ and $0\le x\le r_p$. A feasible split exists for every displayed row. Its cost is at most $W$ since the two forced server sets are disjoint. An extended entry outside the original band costs strictly more than $W$. Thus the row minima are exactly $G_I$.

For $d<d'$ and $x<x'$, the matrix satisfies
\[
       M(d,x)+M(d',x')\le M(d,x')+M(d',x).
\]
Indeed the prefix terms cancel. The increment of $\widehat C_I$ over $d'-d$ steps from $d-x'$ is no larger than the increment over the same number of steps from $d-x$. This is the Monge inequality. It is inherited by every ordered submatrix. In such a submatrix the leftmost minimizing columns cannot move left as the row increases. If they did, the upper row would strictly prefer the right column, and the inequality would force the lower row to prefer it too.

The SMAWK algorithm \cite{smawk} therefore finds all the row minima in a number of probes linear in the row and column counts. Each probe costs constant time given the price tables. The separated prefix and interval contain disjoint client groups, so $r_p+a_I\le n$. The total per candidate last component is $O(n+1)$, including the pointwise update of \eqref{inverseDP}. There are $O(N^2)$ candidates per cut and $N$ cuts.

\subsection{Preparing the arc prices}

Computing a full sorted forced-server list for each arc would introduce an avoidable factor depending on $m$. Equation~\eqref{componentcost} only needs the total cost and the largest $n$ entries. Store these two quantities and the client count for each collection of records. To unite disjoint collections, add the totals and client counts, then merge the two descending lists, stopping after $n$ entries. A discarded cost already has $n$ entries at least as large in its own collection, so truncation preserves every required prefix sum, also in the presence of ties.

Sort the servers once by decreasing cost, grouping by exact start and length as they are scanned. For each start keep a running summary of records of length at most $\ell$. To build the summary of the arc of length $\ell$ starting at $i$, merge this summary at $i$ with the previously computed one for its suffix of length $\ell-1$ starting at $i+1$. The disjoint partition is the same one used for the unweighted containment counts. Whole-circle arcs enter only the summary for $V$. Taking prefix sums of the truncated lists gives every $C_I$.

This preprocessing costs $O(n+m\log(2+m)+N^2(n+1))$ operations. Combining it with the matrix search cost proves Theorem~\ref{allcosts}. The extended values in a probed row are bounded by $2W+(n+1)(W+1)$, which also proves the stated bit bound. The algorithm can work with large integer costs without building a table indexed by their sum.

\section{Finite verification}

The ancillary program \texttt{anc/check.py} compares two procedures for unit costs. The first enumerates surviving server sets, every surviving placement, and recursively all possible choices of a distinct server or no service for the next client. It suffices to remove exactly $k$ servers since additional removals never increase maximum matching size. The second cuts the circle and considers separated runs. It explicitly tries every division of the budget between the last run and the prefix. This supplies a separate check on the packed-interval interpretation even though \eqref{charge} gives a shorter implementation.

For a circle of size $N$ there are $H=N(N-1)+1$ nonempty arcs including the whole circle. The program takes multisets of $n$ client arcs and $m$ uncertainty arcs. For each pair it compares all $m+1$ budgets. The table shows the number of comparisons, with repeated clients and servers counted by their multiplicities.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
Sites & Clients & Servers & Arcs & Comparisons\\
\midrule
2&3&3&3&400\\
3&3&3&7&28\,224\\
4&2&2&13&24\,843\\
\midrule
\multicolumn{4}{l}{Total}&53\,467\\
\bottomrule
\end{tabular}
\end{center}
For example, the middle row has $84$ possible input multisets on each side and four budgets. The comparison includes placements at coincident sites and loss of all servers. 

\lead{Weighted checks}
For the weighted test, each server record consists of an arc and one of the two prices $1,4$. A direct search allows each server either to disappear at its price or to choose a site in its arc. For each resulting placement the recursion for maximum matching gives the actual number left unmatched. Taking suffix minima of costs over this number gives every threshold without using the containment formula.

The second computation builds truncated arc summaries and uses the matrix search in \eqref{combine}. For each client multiset it tests every multiset of $m$ records drawn from $2H$ possibilities. Each instance compares all $n+1$ threshold entries, including the zero target.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
Sites & Clients & Servers & Instances & Thresholds\\
\midrule
1&2&4&5&15\\
2&3&3&560&2\,240\\
3&2&3&15\,680&47\,040\\
4&2&2&31\,941&95\,823\\
\midrule
\multicolumn{3}{l}{Total}&48\,186&145\,118\\
\bottomrule
\end{tabular}
\end{center}
A separate fixed-seed test checks the matrix search against direct minimization in 1,000 convolutions of arbitrary and convex arrays. It includes ties, singleton arrays and unequal lengths. These tests are checks of the implementations. The bounds for unbounded input sizes follow from the preceding proofs.

The companion Lean 4 file verifies the two-sided comparison of maxima from domination maps, the optimal split of an integral budget between two supply counts, and the iterated identity over an arbitrary list of counts. For nonincreasing natural costs it proves the affordability criterion underlying \eqref{componentcost} by induction over retention decisions. It also derives the Monge inequality for integral shifts from nondecreasing first differences. The application of Hall's theorem to independent placements, the decomposition into runs, the sharp example and the complete algorithms are justified in the text.

The cubic dependence on the number of sites comes from repeating a linear-order calculation at every cut. An algorithm that reuses information between adjacent cuts would be useful, especially when the permitted number of outages is small. For weighted outages the same question can be asked for the threshold table. The Monge argument works with a fixed last run. It gives no ordering of minimizers as the cut changes, since both the available arcs and the preceding prefix change with it.

\end{document}